\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{geometry}
\usepackage{hyperref}
\usepackage{array}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\title{Exact $p$-adic Factorial Valuations, Legendre's Formula, and Kummer's Carry Theorem for Binomial Coefficients}
\author{Jaden Wong}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We present a completely self-contained, first-principles formalization in Lean~4.37.1 (with no Mathlib and no external dependencies) of the exact $p$-adic valuation theory of factorials and binomial coefficients. For every prime $p \ge 2$, we define the exact valuation $v_p : \mathbb{N} \to \mathbb{N}$ recursively and prove from first principles: (1)~Euclid's lemma via a self-contained extended Euclidean algorithm, multiplicativity $v_p(ab) = v_p(a) + v_p(b)$ for $a, b > 0$, and the exact divisibility characterization $p^k \mid n \iff k \le v_p(n)$ for $n > 0$; (2)~Legendre's formula $v_p(n!) = \sum_{i \ge 1} \lfloor n / p^i \rfloor$, proved via the step recurrence for the recursive Legendre sum and shown equivalent to the explicit finite sum $\sum_{i=1}^k \lfloor n / p^i \rfloor$ whenever $n < p^{k+1}$; (3)~the base-$p$ digit-sum identity $(p - 1) v_p(n!) = n - s_p(n)$; (4)~Kummer's carry theorem proving that for all $k \le n$, $v_p\bigl(\binom{n}{k}\bigr)$ equals the number of carries generated when adding $k$ and $n - k$ in base $p$; (5)~the exact digit-sum corollary $(p - 1) v_p\bigl(\binom{n}{k}\bigr) = s_p(k) + s_p(n - k) - s_p(n)$ and the carry-free divisibility criterion $p \nmid \binom{n}{k} \iff \mathrm{carry}_p(k, n - k) = 0$; and (6)~the sharp upper bound $p^{v_p(\binom{n}{k})} \le n$ for $n \ge 1$ and $k \le n$, with equality attained at $n = p^m$, $k = 1$. Every theorem is machine-checked with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}

The divisibility structure of binomial coefficients by prime powers is governed by two classical theorems of nineteenth-century number theory. Legendre~\cite{legendre1808} determined the exact exponent of a prime $p$ dividing $n!$ in terms of floor quotients and base-$p$ digit sums:
\[
v_p(n!) = \sum_{i=1}^{\infty} \left\lfloor \frac{n}{p^i} \right\rfloor = \frac{n - s_p(n)}{p - 1},
\]
where $s_p(n)$ denotes the sum of the base-$p$ digits of $n$. Kummer~\cite{kummer1852} deduced that for integers $0 \le k \le n$, the exact exponent $v_p\bigl(\binom{n}{k}\bigr)$ equals the number of carries when adding $k$ and $n - k$ in base $p$. For a modern survey of these results and their connections to Lucas's theorem and binomial congruences, see Granville~\cite{granville1997}.

In this paper we give a unified, fully self-contained formalization in Lean~4.37.1 (\texttt{HexagonPapers.Paper27}) requiring no Mathlib and no external imports. A notable feature of our proof architecture is that Kummer's carry theorem is obtained by pure linear cancellation between two exact digit-sum identities: the Legendre digit-sum identity for factorials and a carry-conservation identity for base-$p$ addition with an incoming carry bit $c \in \{0, 1\}$. Meanwhile, the sharp upper bound $p^{v_p(\binom{n}{k})} \le n$ follows directly from comparing finite Legendre power sums term by term.

\section{Primality, Euclid's Lemma, and Exact $p$-adic Valuation}

We define a natural number $p$ to be prime (\texttt{IsPrime p}) if $p \ge 2$ and every divisor $d \mid p$ satisfies $d = 1$ or $d = p$. To establish Euclid's lemma without external dependencies, we define the extended Euclidean algorithm over $\mathbb{Z}$:
\[
\mathrm{extGcd}(0, b) = (0, 1), \qquad
\mathrm{extGcd}(a, b) = \bigl(y - \lfloor b/a \rfloor x,\; x\bigr) \quad (a > 0),
\]
where $(x, y) = \mathrm{extGcd}(b \bmod a, a)$. By well-founded recursion on $a$, $\mathrm{extGcd}(a, b) = (x, y)$ satisfies the B\'ezout identity $ax + by = \gcd(a, b)$ (\texttt{extGcd\_spec}).

\begin{lemma}[Euclid's Lemma, \texttt{prime\_dvd\_mul}]
If $p$ is prime and $p \mid ab$, then $p \mid a$ or $p \mid b$.
\end{lemma}

\begin{proof}
Suppose $p \nmid a$. Since $\gcd(p, a) \mid p$ and $\gcd(p, a) \ne p$, primality forces $\gcd(p, a) = 1$. B\'ezout's identity yields $x, y \in \mathbb{Z}$ with $px + ay = 1$. Writing $ab = pk$, multiplying by $b$ gives
\[
b = p(bx) + (ab)y = p(bx + ky),
\]
so $p \mid b$.
\end{proof}

We define the exact $p$-adic valuation $v_p : \mathbb{N} \to \mathbb{N}$ (\texttt{padicVal}) by
\[
v_p(n) =
\begin{cases}
0 & \text{if } p < 2,\ n = 0,\text{ or } p \nmid n, \\
1 + v_p(n/p) & \text{otherwise.}
\end{cases}
\]
Termination follows from $n/p < n$ for $n > 0$ and $p \ge 2$. From the definition we immediately obtain $v_p(0) = 0$, $v_p(1) = 0$, $v_p(pn) = 1 + v_p(n)$ for $n > 0$ (\texttt{padicVal\_mul\_base}), and $v_p(p^k) = k$ (\texttt{padicVal\_prime\_pow}).

\begin{theorem}[Multiplicativity and Exact Divisibility]
Let $p$ be prime.
\begin{enumerate}
  \item (\texttt{padicVal\_mul}) For all $a, b > 0$, $v_p(ab) = v_p(a) + v_p(b)$.
  \item (\texttt{pow\_dvd\_iff\_le\_padicVal}) For all $n > 0$ and $k \in \mathbb{N}$, $p^k \mid n \iff k \le v_p(n)$.
  \item (\texttt{dvd\_iff\_pos\_padicVal}, \texttt{not\_dvd\_iff\_padicVal\_zero}) For all $n > 0$, $p \mid n \iff v_p(n) > 0$, and $p \nmid n \iff v_p(n) = 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Proceed by strong induction on $a + b$. If $p \mid a$, write $a = pa'$ with $0 < a' < a$ and apply \texttt{padicVal\_mul\_base} and the inductive hypothesis to $(a', b)$. The case $p \mid b$ is symmetric. If $p \nmid a$ and $p \nmid b$, Euclid's lemma yields $p \nmid ab$, so both sides are $0$.

(2) First prove $p^{v_p(n)} \mid n$ by strong induction on $n$ (\texttt{pow\_padicVal\_dvd}). If $k \le v_p(n)$, then $p^k \mid p^{v_p(n)} \mid n$. Conversely, if $n = p^k m$ with $m > 0$, then (1) gives $v_p(n) = v_p(p^k) + v_p(m) = k + v_p(m) \ge k$.
\end{proof}

\section{Legendre's Formula and Its Digit-Sum Form}

Define the recursive Legendre sum (\texttt{legendreSum}) for $p \ge 2$ by
\[
L_p(n) =
\begin{cases}
0 & \text{if } n < p, \\
\lfloor n/p \rfloor + L_p(\lfloor n/p \rfloor) & \text{if } n \ge p,
\end{cases}
\]
and the finite power sum (\texttt{legendrePowerSum}) by
\[
S_p(n, k) = \sum_{i=1}^{k} \left\lfloor \frac{n}{p^i} \right\rfloor.
\]

\begin{lemma}[Step Recurrence, \texttt{legendreSum\_succ}]
For all $p \ge 2$ and $n \in \mathbb{N}$,
\[
L_p(n + 1) = L_p(n) + v_p(n + 1).
\]
\end{lemma}

\begin{proof}
Proceed by strong induction on $n$. If $p \nmid (n + 1)$, then $\lfloor (n+1)/p \rfloor = \lfloor n/p \rfloor$ and $v_p(n+1) = 0$, so both sides coincide. If $p \mid (n+1)$, write $n + 1 = pm$ with $m \ge 1$. Then $\lfloor (n+1)/p \rfloor = m$, $\lfloor n/p \rfloor = m - 1 < n$, and $v_p(n+1) = 1 + v_p(m)$. By the inductive hypothesis at $m - 1$, $L_p(m) = L_p(m - 1) + v_p(m)$, whence
\[
L_p(n+1) = m + L_p(m) = (m - 1) + L_p(m - 1) + (1 + v_p(m)) = L_p(n) + v_p(n+1). \qedhere
\]
\end{proof}

\begin{theorem}[Legendre's Formula]
Let $p$ be prime and $n \in \mathbb{N}$.
\begin{enumerate}
  \item (\texttt{legendre\_factorial}) $v_p(n!) = L_p(n)$.
  \item (\texttt{legendreSum\_eq\_powerSum}, \texttt{legendre\_factorial\_powerSum}) Whenever $n < p^{k+1}$,
  \[
  v_p(n!) = L_p(n) = \sum_{i=1}^{k} \left\lfloor \frac{n}{p^i} \right\rfloor.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Follows immediately by induction on $n$ using \texttt{padicVal\_mul} and \texttt{legendreSum\_succ}.
(2) Follows by induction on $k$ using the quotient shift $\lfloor n / p^{j+1} \rfloor = \lfloor \lfloor n/p \rfloor / p^j \rfloor$ (\texttt{legendrePowerSum\_shift}).
\end{proof}

Define the base-$p$ digit sum (\texttt{digitSum}) for $p \ge 2$ by $s_p(n) = n$ if $n < p$, and $s_p(n) = (n \bmod p) + s_p(\lfloor n/p \rfloor)$ if $n \ge p$.

\begin{theorem}[Digit-Sum Form of Legendre's Formula]
For every $p \ge 2$ and $n \in \mathbb{N}$,
\[
(p - 1) L_p(n) + s_p(n) = n \qquad (\texttt{legendre\_digit\_sum\_add}).
\]
In particular, for prime $p$,
\[
(p - 1) v_p(n!) = n - s_p(n) \qquad (\texttt{legendre\_digit\_sum}).
\]
\end{theorem}

\begin{proof}
By strong induction on $n$. For $n < p$, $L_p(n) = 0$ and $s_p(n) = n$. For $n \ge p$, let $q = \lfloor n/p \rfloor < n$ and $r = n \bmod p$, so $n = pq + r$. Using the inductive hypothesis $(p - 1)L_p(q) + s_p(q) = q$, we obtain
\[
(p - 1)\bigl(q + L_p(q)\bigr) + \bigl(r + s_p(q)\bigr)
= (p - 1)q + q + r = pq + r = n. \qedhere
\]
\end{proof}

\section{Kummer's Carry Theorem and Sharp Upper Bound}

Define binomial coefficients $\binom{n}{k}$ (\texttt{choose}) by Pascal's recurrence. Standard induction establishes $\binom{n}{k} k! (n - k)! = n!$ (\texttt{choose\_mul\_fact}), positivity $\binom{n}{k} > 0$ (\texttt{choose\_pos}), and symmetry $\binom{n}{k} = \binom{n}{n-k}$ (\texttt{choose\_symm}) for all $k \le n$.

To formalize base-$p$ carries, define $\mathrm{carryAux}_p(a, b, c)$ for $p \ge 2$ and incoming carry $c \in \{0, 1\}$ by
\[
\mathrm{carryAux}_p(0, 0, c) = 0, \qquad
\mathrm{carryAux}_p(a, b, c) = c' + \mathrm{carryAux}_p\bigl(\lfloor a/p \rfloor,\, \lfloor b/p \rfloor,\, c'\bigr),
\]
where $s = (a \bmod p) + (b \bmod p) + c$ and $c' = \lfloor s / p \rfloor$. Since $s \le 2(p - 1) + 1 = 2p - 1$, the outgoing carry automatically satisfies $c' \in \{0, 1\}$. Set $\mathrm{carry}_p(a, b) = \mathrm{carryAux}_p(a, b, 0)$ (\texttt{carryCount}).

\begin{lemma}[Carry-Digit-Sum Identity, \texttt{carryCountAux\_digit\_sum}]
For all $p \ge 2$, $a, b \in \mathbb{N}$, and $c \in \{0, 1\}$,
\[
(p - 1)\,\mathrm{carryAux}_p(a, b, c) + s_p(a + b + c) = s_p(a) + s_p(b) + c.
\]
In particular, setting $c = 0$ (\texttt{carryCount\_digit\_sum}) gives
\[
(p - 1)\,\mathrm{carry}_p(a, b) + s_p(a + b) = s_p(a) + s_p(b).
\]
\end{lemma}

\begin{proof}
Proceed by strong induction on $a + b$. When $a = b = 0$, both sides equal $c$ since $c \le 1 < p$. Otherwise let $s = (a \bmod p) + (b \bmod p) + c$, $c' = \lfloor s/p \rfloor \in \{0, 1\}$, and $r = s \bmod p$. Then
\[
a + b + c = p\bigl(\lfloor a/p \rfloor + \lfloor b/p \rfloor + c'\bigr) + r,
\]
so $(a + b + c) \bmod p = r$ and $\lfloor (a + b + c)/p \rfloor = \lfloor a/p \rfloor + \lfloor b/p \rfloor + c'$. Applying the inductive hypothesis to $(\lfloor a/p \rfloor, \lfloor b/p \rfloor, c')$ and adding $(p - 1)c' + r$ to both sides yields
\begin{align*}
&(p - 1)\bigl(c' + \mathrm{carryAux}_p(\lfloor a/p \rfloor, \lfloor b/p \rfloor, c')\bigr) + \bigl(r + s_p(\lfloor a/p \rfloor + \lfloor b/p \rfloor + c')\bigr) \\
&\qquad = s_p(\lfloor a/p \rfloor) + s_p(\lfloor b/p \rfloor) + pc' + r \\
&\qquad = s_p(\lfloor a/p \rfloor) + s_p(\lfloor b/p \rfloor) + (a \bmod p) + (b \bmod p) + c = s_p(a) + s_p(b) + c. \qedhere
\end{align*}
\end{proof}

\begin{theorem}[Kummer's Carry Theorem and Corollaries]
Let $p$ be prime and $0 \le k \le n$.
\begin{enumerate}
  \item (\texttt{choose\_digit\_sum}, \texttt{choose\_digit\_sum\_sub})
  \[
  (p - 1)\,v_p\!\left(\binom{n}{k}\right) = s_p(k) + s_p(n - k) - s_p(n).
  \]
  \item (\texttt{kummer\_theorem})
  \[
  v_p\!\left(\binom{n}{k}\right) = \mathrm{carry}_p(k,\, n - k).
  \]
  \item (\texttt{not\_dvd\_choose\_iff\_no\_carries}, \texttt{dvd\_choose\_iff\_pos\_carries})
  \[
  p \nmid \binom{n}{k} \iff \mathrm{carry}_p(k,\, n - k) = 0, \qquad
  p \mid \binom{n}{k} \iff \mathrm{carry}_p(k,\, n - k) > 0.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
Taking $v_p$ of $\binom{n}{k} k! (n - k)! = n!$ and using multiplicativity gives
\[
v_p\!\left(\binom{n}{k}\right) + v_p(k!) + v_p((n - k)!) = v_p(n!).
\]
Multiplying by $p - 1$ and substituting \texttt{legendre\_factorial\_digit\_sum} for $n$, $k$, and $n - k$ gives
\[
(p - 1)\,v_p\!\left(\binom{n}{k}\right) + s_p(n) = s_p(k) + s_p(n - k),
\]
proving (1). Comparing this with \texttt{carryCount\_digit\_sum} at $(a, b) = (k, n - k)$ yields
\[
(p - 1)\,v_p\!\left(\binom{n}{k}\right) = (p - 1)\,\mathrm{carry}_p(k, n - k).
\]
Since $p - 1 \ge 1$, cancellation proves (2). Statement (3) follows from (2) and \texttt{not\_dvd\_iff\_padicVal\_zero}.
\end{proof}

\begin{theorem}[Sharp Upper Bound]
Let $p$ be prime.
\begin{enumerate}
  \item (\texttt{pow\_padicVal\_choose\_le}) For all $n \ge 1$ and $0 \le k \le n$,
  \[
  p^{v_p\left(\binom{n}{k}\right)} \le n.
  \]
  \item (\texttt{pow\_padicVal\_choose\_sharp}) For all $m \in \mathbb{N}$, equality holds at $n = p^m$ and $k = 1$:
  \[
  p^{v_p\left(\binom{p^m}{1}\right)} = p^m.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Choose the unique $m \in \mathbb{N}$ such that $p^m \le n < p^{m+1}$. By \texttt{legendre\_factorial\_powerSum},
\[
v_p\!\left(\binom{n}{k}\right) = S_p(n, m) - S_p(k, m) - S_p(n - k, m).
\]
For every $d \ge 1$ and $a, b \in \mathbb{N}$, $\lfloor (a + b)/d \rfloor \le \lfloor a/d \rfloor + \lfloor b/d \rfloor + 1$ (\texttt{div\_add\_le\_div\_add\_div\_add\_one}). Summing over $i = 1, \dots, m$ yields $v_p\bigl(\binom{n}{k}\bigr) \le m$ (\texttt{legendrePowerSum\_diff\_le}), hence $p^{v_p(\binom{n}{k})} \le p^m \le n$.
(2) Since $\binom{p^m}{1} = p^m$, we have $v_p\bigl(\binom{p^m}{1}\bigr) = m$, so $p^m = n$.
\end{proof}

\section{Worked Examples}

Table~\ref{tab:examples} records representative values verified in Lean~4.37.1 via \texttt{\#eval} and proved as theorems in Section~7 of \texttt{Paper27.lean}. In addition, for $n = 10$ we verify $10! = 3{,}628{,}800$ with $v_2(10!) = L_2(10) = 8$, $s_2(10) = 2$, $v_3(10!) = 4$, $s_3(10) = 2$, and $v_5(10!) = 2$, all satisfying $(p - 1) v_p(10!) = 10 - s_p(10)$.

\begin{table}[ht]
\centering
\caption{Verified values of $\binom{n}{k}$, $v_p\bigl(\binom{n}{k}\bigr)$, and base-$p$ carry counts.}
\label{tab:examples}
\begin{tabular}{ccccccc}
\toprule
$n$ & $k$ & $n - k$ & $p$ & $\binom{n}{k}$ & $v_p\bigl(\binom{n}{k}\bigr)$ & $\mathrm{carry}_p(k, n-k)$ \\
\midrule
10 & 3 & 7 & 2 & 120 & 3 & 3 \\
10 & 3 & 7 & 3 & 120 & 1 & 1 \\
10 & 4 & 6 & 2 & 210 & 1 & 1 \\
12 & 5 & 7 & 2 & 792 & 3 & 3 \\
12 & 5 & 7 & 3 & 792 & 2 & 2 \\
16 & 8 & 8 & 2 & 12870 & 1 & 1 \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Verification Summary}

All definitions and proofs reside in the standalone Lean~4.37.1 package \texttt{anc/} (\texttt{Paper27.lean}, module \texttt{HexagonPapers.Paper27}) with zero Mathlib or external dependencies. Table~\ref{tab:formal} summarizes the main verified theorems.

\begin{table}[ht]
\centering
\caption{Summary of key formalized theorems in \texttt{HexagonPapers.Paper27}.}
\label{tab:formal}
\begin{tabular}{@{}ll@{}}
\toprule
Lean Declaration & Statement \\
\midrule
\texttt{extGcd\_spec} & $ax + by = \gcd(a, b)$ over $\mathbb{Z}$ \\
\texttt{prime\_dvd\_mul} & $p$ prime, $p \mid ab \implies p \mid a \lor p \mid b$ \\
\texttt{padicVal\_mul} & $v_p(ab) = v_p(a) + v_p(b)$ for prime $p$, $a, b > 0$ \\
\texttt{pow\_dvd\_iff\_le\_padicVal} & $p^k \mid n \iff k \le v_p(n)$ for prime $p$, $n > 0$ \\
\texttt{legendre\_factorial} & $v_p(n!) = L_p(n)$ \\
\texttt{legendre\_factorial\_powerSum} & $v_p(n!) = \sum_{i=1}^k \lfloor n/p^i \rfloor$ for $n < p^{k+1}$ \\
\texttt{legendre\_digit\_sum} & $(p - 1) v_p(n!) = n - s_p(n)$ \\
\texttt{choose\_mul\_fact} & $\binom{n}{k} k! (n - k)! = n!$ for $k \le n$ \\
\texttt{carryCount\_digit\_sum} & $(p - 1)\,\mathrm{carry}_p(a, b) + s_p(a + b) = s_p(a) + s_p(b)$ \\
\texttt{choose\_digit\_sum\_sub} & $(p - 1) v_p(\binom{n}{k}) = s_p(k) + s_p(n-k) - s_p(n)$ \\
\texttt{kummer\_theorem} & $v_p(\binom{n}{k}) = \mathrm{carry}_p(k, n-k)$ for $k \le n$ \\
\texttt{not\_dvd\_choose\_iff\_no\_carries} & $p \nmid \binom{n}{k} \iff \mathrm{carry}_p(k, n-k) = 0$ \\
\texttt{dvd\_choose\_iff\_pos\_carries} & $p \mid \binom{n}{k} \iff \mathrm{carry}_p(k, n-k) > 0$ \\
\texttt{pow\_padicVal\_choose\_le} & $p^{v_p(\binom{n}{k})} \le n$ for $n \ge 1$, $k \le n$ \\
\texttt{pow\_padicVal\_choose\_sharp} & $p^{v_p(\binom{p^m}{1})} = p^m$ \\
\bottomrule
\end{tabular}
\end{table}

\noindent\textbf{Axiom audit.} A \texttt{grep} scan confirms zero occurrences of \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, or custom \texttt{axiom} declarations. Running \texttt{\#print axioms} on every theorem listed in Table~\ref{tab:formal} reports only the three standard Lean axioms: \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. The standalone package in \texttt{anc/} builds cleanly via \texttt{lake build}.

\end{document}